\documentclass[11pt,a4paper]{amsart}
\usepackage{iftex}
\ifPDFTeX
  \usepackage[T1]{fontenc}
  \usepackage[utf8]{inputenc}
\fi
\usepackage{lmodern,microtype}
\usepackage[margin=28mm]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{enumerate}
\usepackage{xcolor}
\usepackage[colorlinks=true,linkcolor=blue!45!black,citecolor=blue!45!black,urlcolor=blue!45!black]{hyperref}

\hypersetup{
  pdftitle={Nonfilling loops and integral homology of surface covers},
  pdfauthor={Weining Huang}
}

\newtheorem{maintheorem}{Theorem}

\makeatletter
\newtheorem*{rep@theorem}{\rep@title}
\newcommand{\newreptheorem}[2]{%
  \newenvironment{rep#1}[1]{%
    \def\rep@title{#2 \ref*{##1}}%
    \begin{rep@theorem}}%
    {\end{rep@theorem}}}
\makeatother
\newreptheorem{maintheorem}{Theorem}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}

\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{construction}[theorem]{Construction}
\newtheorem{example}[theorem]{Example}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\numberwithin{equation}{section}

\newcommand{\Z}{\mathbb{Z}}
\newcommand{\Q}{\mathbb{Q}}
\newcommand{\C}{\mathbb{C}}
\newcommand{\F}{\mathbb{F}}
\newcommand{\im}{\operatorname{im}}
\newcommand{\Span}{\operatorname{span}}

\title[Nonfilling loops and homology of surface covers]{Nonfilling loops and integral homology of surface covers}

\author{Weining Huang}
\email{2451908649@qq.com}
\email{26114020013@m.fudan.edu.cn}

\date{November 7, 2026}

\begin{document}

\begin{abstract}
For every genus $g\ge 2$, we prove that every nontrivial finite abelian group on at most $g-1$ generators occurs, up to isomorphism, as the quotient of $H_1(Z;\Z)$ for a connected regular unbranched class-two nilpotent cover $Z\to\Sigma_g$ by the subgroup generated by closed loops projecting to nonfilling loops, answering questions of Kent and of Boggi, Putman, and Salter negatively. In genus two, an explicit regular unbranched metabelian cover $Z\to\Sigma_2$ shows that homology from loops in embedded pairs of pants can be strictly smaller than nonfilling-loop homology. For free groups $F_r$ and punctured spheres $S_{0,b}$, exterior-square quotients give elementary abelian quotients of rank up to $r/2$ modulo separable elements whenever $r\ge 4$ is even (and in particular $(\Z/p)^2$ on $S_{0,5}$). Passing to degree-three truncated Magnus expansions gives finite $p$-group covers with $\Z/p$ quotients for all $r\ge 2$, all $b\ge 4$, and every prime $p$.
\end{abstract}

\maketitle
\setcounter{tocdepth}{1}
\tableofcontents

\subsection*{Declaration of Generative AI Use}
During the preparation of this manuscript, the author used generative AI tools (such as [Gemini / ChatGPT]) solely to improve readability, polish the English exposition, and assist with LaTeX formatting. All mathematical ideas, constructions, proofs, and conclusions were conceived and independently verified by the author, who takes full responsibility for the content of this paper.

\section{Introduction}
\label{sec:intro}

Given a finite cover $q\colon Z\to\Sigma$ of a surface or a graph, one would like to know how much of $H_1(Z;\Z)$ or $H_1(Z;\Q)$ comes from lifts of restricted families of loops on $\Sigma$. On a closed connected oriented surface $\Sigma_g$ of genus $g\ge 2$, three natural classes of loops arise: simple closed curves, loops inside embedded pairs of pants, and nonfilling loops.

\begin{definition}\label{def:core-subgroups}
Let $\Sigma_g$ be a closed connected oriented surface of genus $g\ge 2$, and let $q\colon Z\to\Sigma_g$ be a connected finite unbranched cover. Using $q_*$, we identify $K=\pi_1(Z,z_0)$ with a finite-index subgroup of $\Pi=\pi_1(\Sigma_g,q(z_0))$.
\begin{enumerate}[{\rm (1)}]
\item \emph{Simple-curve homology.} A simple closed curve on $\Sigma_g$ is \emph{essential} if it is not nullhomotopic in $\Sigma_g$. The \emph{simple-curve homology subgroup} $L(Z/\Sigma_g)\subseteq H_1(Z;\Z)$ is generated by the homology classes of closed loops in $Z$ whose projections under $q$ are powers of simple closed curves on $\Sigma_g$. Equivalently, it is generated by all connected components (the \emph{elevations}) of $q^{-1}(\gamma)$ as $\gamma$ varies over simple closed curves on $\Sigma_g$.
\item \emph{Pants homology.} An \emph{embedded pair of pants} in $\Sigma_g$ is a compact embedded subsurface $P\subset\Sigma_g$ homeomorphic to a three-holed sphere. The \emph{pants homology subgroup} $P(Z/\Sigma_g)\subseteq H_1(Z;\Z)$ is the subgroup generated by the homology classes of all closed loops in $Z$ whose projections under $q$ lie in some embedded pair of pants in $\Sigma_g$ (allowing self-intersecting projections and nullhomotopic boundary circles).
\item \emph{Nonfilling-loop homology.} A closed loop $\gamma\colon S^1\to\Sigma_g$ is \emph{nonfilling} if it is freely homotopic into $\Sigma_g\setminus\alpha$ for some essential simple closed curve $\alpha\subset\Sigma_g$. At the level of fundamental groups, $K_{\mathrm{nf}}(Z/\Sigma_g)\subseteq K$ is the subgroup generated by all elements $w\in K$ whose free homotopy class on $\Sigma_g$ is represented by a nonfilling loop; at the level of homology, the \emph{nonfilling-loop homology subgroup} $L_{\mathrm{nf}}(Z/\Sigma_g)\subseteq H_1(Z;\Z)$ is the subgroup generated by the homology classes of all closed loops in $Z$ whose projections under $q$ are nonfilling on $\Sigma_g$.
\end{enumerate}
\end{definition}

Because every essential simple closed curve on $\Sigma_g$ ($g\ge 2$) embeds as a boundary curve of an embedded pair of pants, we have $L(Z/\Sigma_g)\subseteq P(Z/\Sigma_g)$. Likewise, every loop supported in an embedded pair of pants $P\subset\Sigma_g$ is nonfilling: if some boundary circle $c$ of $P$ is essential in $\Sigma_g$, pushing the loop into the interior of $P$ homotopes it into $\Sigma_g\setminus c$, whereas if all three boundary circles are nullhomotopic in $\Sigma_g$, then $\pi_1(P)\to\pi_1(\Sigma_g)$ is trivial and the loop is nullhomotopic. These subgroups therefore sit in a chain
\begin{equation}\label{eq:homology-filtration}
 L(Z/\Sigma_g)\subseteq P(Z/\Sigma_g)\subseteq L_{\mathrm{nf}}(Z/\Sigma_g)\subseteq H_1(Z;\Z).
\end{equation}
Previous work has examined where generation holds over $\Q$ or $\Z$ in \eqref{eq:homology-filtration}, as well as in the analogous setting of free groups and punctured spheres. Here we resolve the integral generation questions for $P(Z/\Sigma_g)$ and $L_{\mathrm{nf}}(Z/\Sigma_g)$, together with their counterparts for free groups and punctured spheres.

\subsection{From simple curves to pants and nonfilling loops}

We first recall what is known about $L(Z/\Sigma_g)$. Over $\Q$, Farb and Hensel \cite[Proposition~8.4]{FH} noted that $L(Z/\Sigma_g)\otimes\Q=H_1(Z;\Q)$ holds for all finite unbranched abelian covers, and Boggi, Putman, and Salter \cite[Proposition~5.3]{BPS} showed that elevations of nonseparating simple closed curves already suffice in that case. In general, however, simple-curve generation fails over both $\Z$ and $\Q$:
\begin{itemize}
\item \emph{Integral failure:} Koberda and Santharoubane \cite{KS} (via quantum representations) and Irmer \cite{Irmer} (via iterated homology covers) constructed finite covers with $L(Z/\Sigma_g)\subsetneq H_1(Z;\Z)$, and Boggi, Putman, and Salter \cite[Theorem~C and \S 5]{BPS} constructed nilpotent covers of class two in which elevations of nonseparating simple closed curves fail to generate integrally.
\item \emph{Rational failure:} Malestein and Putman \cite[Theorem~B]{MP} constructed finite \emph{branched} covers (taking elevations of simple closed curves avoiding the branch locus) whose simple-curve homology spans a proper rational subspace of $H_1(Z;\Q)$. For \emph{unbranched} covers, examples with $L(Z/\Sigma_g)\otimes\Q\subsetneq H_1(Z;\Q)$ were later found in genus two by Markovi\'c and To\v{s}i\'c \cite[Theorem~1.3]{MT}, in every genus $g\ge 2$ with odd prime-power degree by Klukowski \cite[Theorem~1]{Klukowski}, and in genus two for a degree-$36$ cover from the Bogomolov--Tschinkel construction \cite{BT} studied by Landesman and Litt \cite[Proposition~6.7 and Theorem~6.8]{LL}.
\end{itemize}

Over $\Q$, Boggi, Putman, and Salter \cite[Theorem~D]{BPS} showed that passing from simple curves to pairs of pants restores generation: $P(Z/\Sigma_g)\otimes\Q=H_1(Z;\Q)$ for every finite cover $q\colon Z\to\Sigma_g$. By \eqref{eq:homology-filtration}, $L_{\mathrm{nf}}(Z/\Sigma_g)\otimes\Q=H_1(Z;\Q)$ follows immediately, so both integral quotients $H_1(Z;\Z)/P(Z/\Sigma_g)$ and $H_1(Z;\Z)/L_{\mathrm{nf}}(Z/\Sigma_g)$ are always finite abelian groups.

Over $\Z$, however, both generation questions remained open: Kent \cite{KentNF} asked whether $L_{\mathrm{nf}}(Z/\Sigma_g)=H_1(Z;\Z)$ always holds for closed surfaces $\Sigma_g$ ($g\ge 2$) and highlighted the analogous question for the five-punctured sphere $S_{0,5}$ (see also Eastham \cite[Question~1.7]{Eastham}), while Boggi, Putman, and Salter \cite[Question~1.7]{BPS} asked whether $P(Z/\Sigma_g)=H_1(Z;\Z)$ always holds. Our first result gives a negative answer to Kent's question for closed surfaces, and hence also to \cite[Question~1.7]{BPS}, in every genus $g\ge 2$. In fact, every finite abelian group on at most $g-1$ generators occurs as the quotient.

\begin{maintheorem}\label{thm:nonfilling}
Let $g\ge 2$. For every nontrivial finite abelian group $C$ generated by at most $g-1$ elements, there exists a connected regular unbranched cover $q\colon Z\to\Sigma_g$ whose deck transformation group is nilpotent of class at most two such that
\[
 H_1(Z;\Z)/L_{\mathrm{nf}}(Z/\Sigma_g)\simeq C.
\]
Moreover, $K_{\mathrm{nf}}=K_{\mathrm{nf}}(Z/\Sigma_g)$ is normal in $K=\pi_1(Z)$ and $K/K_{\mathrm{nf}}\simeq C$.
\end{maintheorem}

Here class two is sharp: nonfilling elements always generate $\pi_1(Z)$ for finite regular unbranched abelian covers of $\Sigma_g$ ($g\ge 2$), as we check in Proposition~\ref{prop:abelian-nonfilling}. When the modulus is prime, Proposition~\ref{prop:pfaffian-nf} determines the exact nonfilling quotient for every central subgroup in our construction and shows that one cannot exceed $g-1$ generators inside this family.

Knowing that $L_{\mathrm{nf}}(Z/\Sigma_g)$ can fail to be all of $H_1(Z;\Z)$ leaves open whether $P(Z/\Sigma_g)$ and $L_{\mathrm{nf}}(Z/\Sigma_g)$ coincide integrally, or whether positive-genus nonfilling subsurfaces (for instance, embedded one-holed tori) contribute additional classes. In genus two, they do not coincide.

\begin{maintheorem}\label{thm:pants}
There exists a connected regular unbranched metabelian cover $q\colon Z\to\Sigma_2$ with
\[
 P(Z/\Sigma_2)\subsetneq L_{\mathrm{nf}}(Z/\Sigma_2).
\]
Specifically, taking $q$ to be the composite $Z\to Y\to\Sigma_2$ of the full mod-$2$ homology cover $Y\to\Sigma_2$ (of degree $16$ and genus $17$) followed by the full mod-$17$ homology cover $Z\to Y$, there is a surjective homomorphism $\lambda\colon H_1(Z;\Z)\twoheadrightarrow\Z/17$ that vanishes on $P(Z/\Sigma_2)$ and, for every embedded one-holed torus $T\subset\Sigma_2$ (whose boundary circle is separating in $\Sigma_2$), maps the subgroup generated by the homology classes of closed loops in $q^{-1}(T)$ onto $\Z/17$.
\end{maintheorem}

Together with Malestein--Putman \cite{MP}, Markovi\'c--To\v{s}i\'c \cite{MT}, Klukowski \cite{Klukowski}, and Theorems~\ref{thm:nonfilling} and~\ref{thm:pants}, every inclusion in the integral filtration \eqref{eq:homology-filtration} can be strict.

\subsection{Separable elements in free groups and punctured spheres}

The same circle of questions has been studied for finite covers of graphs (free groups $F_r$) and punctured spheres $S_{0,b}$.

\begin{definition}\label{def:separable-nonfilling}
\mbox{}
\begin{enumerate}[{\rm (1)}]
\item Call a simple closed curve on a punctured oriented surface $S$ (such as $S_{0,b}$) \emph{essential} if it is neither nullhomotopic nor peripheral, and call a closed loop \emph{nonfilling} if it can be freely homotoped into $S\setminus\alpha$ for some essential simple closed curve $\alpha\subset S$. For a connected finite unbranched cover $q\colon Z\to S$ with $K=\pi_1(Z)$, define $K_{\mathrm{nf}}(Z/S)\subseteq K$ and $L_{\mathrm{nf}}(Z/S)\subseteq H_1(Z;\Z)$ just as in Definition~\ref{def:core-subgroups}(3).
\item In a finitely generated free group $F_r$ of rank $r\ge 2$, an element $s\in F_r$ is \emph{separable} if $s$ belongs to a proper free factor $A\subsetneq F_r$ (that is, $F_r=A*B$ with $B\ne 1$). For a finite-index normal subgroup $K\triangleleft F_r$, set
\[
 K_{\mathrm{sep}}=\langle s\in K : s\text{ is separable in }F_r\rangle\triangleleft K,
\]
and let $L_{\mathrm{sep}}(K)\subseteq H_1(K;\Z)=K^{\mathrm{ab}}$ be the image of $K_{\mathrm{sep}}$ under abelianization.
\end{enumerate}
\end{definition}

For $r=2$, separable elements are precisely powers of primitive elements, and Farb and Hensel \cite[Theorem~1.7]{FH} proved that closed lifts (powers) of primitive elements in a finite-index normal subgroup $K\triangleleft F_2$ need not span $H_1(K;\C)$ (which in particular already produces a fixed cover of $F_2$ whose integral quotient surjects onto $\Z/p$ for every prime $p$). In higher rank, Eastham \cite[Questions~1.1 and~1.8]{Eastham} asked whether $K_{\mathrm{sep}}=K$ or $L_{\mathrm{sep}}(K)=H_1(K;\Z)$ always holds for finite-index normal subgroups $K\triangleleft F_r$, and Kent \cite{KentNF} asked whether $L_{\mathrm{nf}}(Z/S_{0,5})=H_1(Z;\Z)$ always holds for finite covers of the five-punctured sphere.

The next two theorems answer Eastham's questions in all ranks $r\ge 3$, as well as Kent's question for $S_{0,5}$ and more generally for $S_{0,b}$ ($b\ge 4$). For even $r\ge 4$, exterior-square quotients give elementary abelian quotients of rank up to $r/2$ for both $K/K_{\mathrm{sep}}$ and $H_1(K;\Z)/L_{\mathrm{sep}}(K)$; taking $r=4$ yields $(\Z/p)^2$ on $S_{0,5}$.

\begin{maintheorem}\label{thm:separable-even}
Let $p$ be an odd prime.
\begin{enumerate}[{\rm (1)}]
\item If $r\ge 4$ is even and $1\le d\le r/2$, then $F_r$ has a normal subgroup $K$ of index $p^{r+\binom{r}{2}-d}$ satisfying
\[
 K/K_{\mathrm{sep}}\simeq H_1(K;\Z)/L_{\mathrm{sep}}(K)\simeq(\Z/p)^d.
\]
\item The five-punctured sphere $S_{0,5}$ admits a connected regular unbranched cover $q\colon Z\to S_{0,5}$ of degree $p^8$ with
\[
 \pi_1(Z)/K_{\mathrm{nf}}(Z/S_{0,5})\simeq H_1(Z;\Z)/L_{\mathrm{nf}}(Z/S_{0,5})\simeq(\Z/p)^2.
\]
\end{enumerate}
\end{maintheorem}

Exterior squares do not work when $r$ is odd or $p=2$; to handle all ranks $r\ge 2$, all primes $p$, and all $S_{0,b}$ ($b\ge 4$) at once, we use a degree-three truncated Magnus expansion.

\begin{maintheorem}\label{thm:separable-all}
For every prime $p$:
\begin{enumerate}[{\rm (1)}]
\item For every integer $r\ge 2$, there exists a finite-index normal subgroup $K\triangleleft F_r$ with finite $p$-group quotient $F_r/K$ such that $H_1(K;\Z)/L_{\mathrm{sep}}(K)$ surjects onto $\Z/p$.
\item For every integer $b\ge 4$, there exists a connected regular unbranched cover $q\colon Z\to S_{0,b}$ with finite $p$-group deck group such that $H_1(Z;\Z)/L_{\mathrm{nf}}(Z/S_{0,b})$ surjects onto $\Z/p$.
\end{enumerate}
\end{maintheorem}

\subsection{Proof ideas and conventions}

For Theorems~\ref{thm:nonfilling} and~\ref{thm:separable-even}, any nonfilling loop on $\Sigma_g$ ($g\ge 2$) is freely homotopic into the complement $F$ of a nonseparating simple closed curve, and $H_1(F;\Z)$ embeds as a primitive hyperplane in $H_1(\Sigma_g;\Z)$. We construct a finite class-two nilpotent quotient $\psi\colon\pi_1(\Sigma_g)\twoheadrightarrow E$ whose center $W$ is the exterior square of $H_1(\Sigma_g;\Z/m)$ modulo the symplectic class $\Omega$. If a loop in $F$ has trivial homology mod $N$ (with $N=m$ for $m$ odd and $N=2m$ for $m$ even), then it is a product of commutators and $N$th powers in $\pi_1(F)$, so its central image lies in $\im(\bigwedge^2 H_1(F;\Z/m)\to W)$. Exterior-square class-two groups over fields were used by Gow and Quinlan \cite[\S 2]{GQ} to avoid decomposable bivectors, and \cite[Lemma~3]{GQ} bounds by $g$ the dimension of any subspace of alternating bilinear forms on $\F_p^{2g}$ with no nonzero singular elements. Passing from fields to $\Z/m$, we use multiplication matrices in a free $\Z/m$-algebra of rank $g$ to produce a rank-$g$ submodule of $\bigwedge^2 H_1(\Sigma_g;\Z/m)$ that avoids every cut hyperplane modulo $\Omega$ (Lemma~\ref{lem:nf-pencil}). At the same time, $\ker\psi$ is normally generated by words involving at most three standard generators, which automatically miss a dual simple closed curve (Lemma~\ref{lem:nf-kernel}). Dropping the surface relation yields Theorem~\ref{thm:separable-even}.

To separate pants homology from nonfilling loops in Theorem~\ref{thm:pants}, we build $Z\to\Sigma_2$ in two steps. First, in the full mod-$2$ homology cover $p\colon Y\to\Sigma_2$ (genus $17$), any component $P'$ lying over an essential pair of pants turns out to have genus zero and connected complement; thus $H_1(P';\Z)\hookrightarrow H_1(Y;\Z)$ is primitive and isotropic (Lemma~\ref{lem:pants-lift}). Since $17$ is odd and equals $g(Y)$, the mod-$17$ intersection pairing gives a Heisenberg quotient of $\pi_1(Y)$, inducing $\lambda\colon H_1(Z;\Z)\twoheadrightarrow\Z/17$ on the mod-$17$ homology cover $Z\to Y$. This character kills $P(Z/\Sigma_2)$, whereas components over an embedded one-holed torus in $\Sigma_2$ have genus one in $Y$ and supply commutators with $\lambda$-value $\pm 1$ (Lemma~\ref{lem:one-holed-torus-lift}).

When $r$ is odd, every bivector in $\bigwedge^2 V$ is singular, so Theorem~\ref{thm:separable-all} instead uses the degree-three truncated Magnus map $\mu\colon F_r\to 1+J$ in $B=\bigoplus_{k=0}^3 V^{\otimes k}$ over $\F_p$. Contracting the first tensor factor shows that $z=\sum_{i=1}^r [X_i,[X_i,X_{i+1}]]$ cannot lie in $U^{\otimes 3}$ for any proper subspace $U\subsetneq V$, in any characteristic $p$. Taking $K=\mu^{-1}(\langle 1+z\rangle)$ then kills all separable elements under $\mu|_K$, and the $S_{0,b}$ statement drops out of $\pi_1(S_{0,b})\cong F_{b-1}$.

The rest of the paper is arranged as follows: Section~\ref{sec:nonfilling} proves Theorem~\ref{thm:nonfilling} (along with a hyperbolic minimal-crossing filling loop on $\Sigma_2$, the abelian-cover result, and the prime-field rank bound), Section~\ref{sec:pants} proves Theorem~\ref{thm:pants}, and Section~\ref{sec:nf-free} proves Theorems~\ref{thm:separable-even} and~\ref{thm:separable-all}. Throughout, $\Sigma_g$ is a closed connected oriented surface of genus $g$, $S_{0,b}$ is the $b$-punctured sphere, $[x,y]=xyx^{-1}y^{-1}$, $G^{\mathrm{ab}}=G/[G,G]$, and $\omega(-,-)$ is the algebraic intersection pairing. When $Z\to\Sigma$ is a finite unbranched cover with $K=\pi_1(Z)\le\pi_1(\Sigma)$, we identify $H_1(Z;\Z)$ with $K^{\mathrm{ab}}$.

\section{Nonfilling loops and class-two surface group quotients}
\label{sec:nonfilling}

\subsection{The class-two surface group quotient}

Let $q\colon Z\to\Sigma_g$ ($g\ge 2$) be a connected finite regular unbranched cover with $K=\pi_1(Z,z_0)\triangleleft\Pi=\pi_1(\Sigma_g,q(z_0))$. Conjugation in $\Pi$ preserves both $K$ and free homotopy classes on $\Sigma_g$, so $K_{\mathrm{nf}}(Z/\Sigma_g)$ is normal in $\Pi$ (and hence in $K$). Under the Hurewicz map $K\twoheadrightarrow K^{\mathrm{ab}}=H_1(Z;\Z)$, its image is $L_{\mathrm{nf}}(Z/\Sigma_g)$.

\begin{construction}\label{con:class-two-quotient}
Fix an integer $g\ge 2$ and a modulus $m>1$. Set $R=\Z/m$ and
\[
 N=\begin{cases}
 m, & \text{if } m \text{ is odd},\\
 2m, & \text{if } m \text{ is even}.
 \end{cases}
\]
Choose standard symplectic generators $a_1,b_1,\ldots,a_g,b_g$ of $\Pi=\pi_1(\Sigma_g)$ subject to
\begin{equation}\label{eq:surface-relator}
 \prod_{i=1}^g [a_i,b_i]=1.
\end{equation}
Denote by $e_i,f_i$ the images of $a_i,b_i$ in $V_R=H_1(\Sigma_g;R)$, set $V_N=H_1(\Sigma_g;\Z/N)$, and define
\[
 \Omega=\sum_{i=1}^g e_i\wedge f_i\in\bigwedge\nolimits^2_R V_R,\qquad
 W=\bigwedge\nolimits^2_R V_R\Big/R\Omega.
\]
Since the coefficient of $e_1\wedge f_1$ in $\Omega$ is $1$, $R\Omega$ is a free direct summand of $\bigwedge^2_R V_R$, so $W$ is a free $R$-module of rank $\binom{2g}{2}-1$.

Enumerate the symplectic basis of $V_R$ as $(z_1,\dots,z_{2g})=(e_1,f_1,\dots,e_g,f_g)$, with corresponding generators $x_1,\dots,x_{2g}$ of $\Pi$. For $u,v\in V_N$, let $\bar u,\bar v\in V_R$ be their mod-$m$ reductions with coordinates $\bar u_i,\bar v_j\in R$ in $(z_1,\dots,z_{2g})$, and define the bilinear map $b\colon V_N\times V_N\to W$ by
\[
 b(u,v)=\sum_{1\le i<j\le 2g}\bar u_i\bar v_j\,[z_i\wedge z_j]\in W,
\]
where brackets denote cosets modulo $R\Omega$. On $E=V_N\times W$, define a product by
\begin{equation}\label{eq:E-mult}
 (u,s)(v,t)=\bigl(u+v,\,s+t+b(u,v)\bigr)\qquad (u,v\in V_N,\; s,t\in W).
\end{equation}
For each $1\le r\le 2g$, write $[x_r]_N$ for the class of $x_r$ in $V_N$, and send $x_r\mapsto ([x_r]_N,0)\in E$.
\end{construction}

\begin{lemma}\label{lem:E-properties}
With the operation \eqref{eq:E-mult}, $E=V_N\times W$ is a finite class-two nilpotent group of order $N^{2g}m^{\binom{2g}{2}-1}$. Moreover:
\begin{enumerate}[{\rm (1)}]
\item The identity is $1_E=(0,0)$, $\{0\}\times W$ is central in $E$, and for $(u,s),(v,t)\in E$,
\begin{equation}\label{eq:E-comm}
 [(u,s),(v,t)]=\bigl(0,\,[\bar u\wedge\bar v]\bigr),
\end{equation}
where $\bar u,\bar v\in V_R$ are the mod-$m$ reductions of $u,v$.
\item Every $(u,s)\in E$ satisfies $(u,s)^N=1_E$.
\item The assignment $x_r\mapsto([x_r]_N,0)$ extends to a surjection $\psi\colon\Pi\twoheadrightarrow E$ whose first coordinate is the mod-$N$ Hurewicz map $\Pi\twoheadrightarrow V_N$.
\end{enumerate}
\end{lemma}

\begin{proof}
Bi-additivity of $b$ gives associativity of \eqref{eq:E-mult}, with identity $1_E=(0,0)$ and inverse $(u,s)^{-1}=(-u,-s+b(u,u))$. Since $b(u,0)=b(0,v)=0$, $\{0\}\times W$ is central with quotient $V_N$. Expanding $(u,s)(v,t)(u,s)^{-1}(v,t)^{-1}$ yields $(0,b(u,v)-b(v,u))$, and
\[
 b(u,v)-b(v,u)=\sum_{1\le i<j\le 2g}(\bar u_i\bar v_j-\bar v_i\bar u_j)[z_i\wedge z_j]=[\bar u\wedge\bar v],
\]
which is \eqref{eq:E-comm}. For $g\ge 2$ and $m>1$, $W\ne 0$ is spanned by these commutators, so $E$ has class two and order $N^{2g}m^{\binom{2g}{2}-1}$.

Induction on $k\ge 1$ shows $(u,s)^k=(ku,\,ks+\binom{k}{2}b(u,u))$. Both $N$ and $\binom{N}{2}$ are multiples of $m$ (for $m$ odd, $\binom{m}{2}=m(m-1)/2$; for $m$ even, $\binom{2m}{2}=m(2m-1)$), proving (2). Finally, \eqref{eq:E-comm} sends the surface relator \eqref{eq:surface-relator} to
\[
 \prod_{i=1}^g \bigl[([a_i]_N,0),([b_i]_N,0)\bigr]=\Bigl(0,\,\Bigl[\sum_{i=1}^g e_i\wedge f_i\Bigr]\Bigr)=(0,[\Omega])=1_E,
\]
so $\psi\colon\Pi\to E$ is a homomorphism. Its first coordinate is $\Pi\twoheadrightarrow V_N$, and $\psi([x_i,x_j])=(0,[z_i\wedge z_j])$ generate $\{0\}\times W$, giving surjectivity and (3).
\end{proof}

\begin{lemma}\label{lem:nf-kernel}
For $\psi\colon\Pi\twoheadrightarrow E$ as above and $(x_1,\dots,x_{2g})=(a_1,b_1,\dots,a_g,b_g)$, the kernel $\ker\psi$ is the normal closure in $\Pi$ of
\begin{equation}\label{eq:nf-relators}
 x_i^N,\qquad [x_i,x_j]^m,\qquad [[x_i,x_j],x_k]\qquad (1\le i,j,k\le 2g).
\end{equation}
Every word in \eqref{eq:nf-relators} represents a nonfilling loop on $\Sigma_g$, so $\ker\psi$ is generated by nonfilling elements.
\end{lemma}

\begin{proof}
Write $J\triangleleft\Pi$ for the normal closure of \eqref{eq:nf-relators}. Lemma~\ref{lem:E-properties} gives $J\subseteq\ker\psi$, so $\psi$ factors through $\Pi/J\twoheadrightarrow E$. In $\Pi/J$, the commutators $[x_i,x_j]$ ($i<j$) are central of order dividing $m$, and each $x_i$ has order dividing $N$. Commuting generators past one another via $x_j x_i=x_i x_j[x_i,x_j]^{-1}$ puts every element of $\Pi/J$ in the form
\[
 x_1^{r_1}\cdots x_{2g}^{r_{2g}}\prod_{1\le i<j\le 2g}[x_i,x_j]^{s_{ij}}\qquad (0\le r_i<N,\; 0\le s_{ij}<m).
\]
By \eqref{eq:surface-relator}, $[x_1,x_2]=\prod_{k=2}^g [x_{2k-1},x_{2k}]^{-1}$ in $\Pi/J$. This gives $|\Pi/J|\le N^{2g}m^{\binom{2g}{2}-1}=|E|$, so $\Pi/J\xrightarrow{\sim}E$ and $\ker\psi=J$.

To see that the relators \eqref{eq:nf-relators} are nonfilling, glue paired sides of a $4g$-gon along $a_1,b_1,a_1^{-1},b_1^{-1},\dots,a_g,b_g,a_g^{-1},b_g^{-1}$ to obtain $\Sigma_g$. The boundary edges project to a bouquet of circles representing $x_1,\dots,x_{2g}$ whose complement is the open polygon. Connecting the midpoints of the edges $x_r$ and $x_r^{-1}$ across the interior gives a simple closed curve $\alpha_r\subset\Sigma_g$ meeting $x_r$ once transversely and disjoint from $x_s$ for all $s\ne r$. Here $\omega(\alpha_r,x_r)=\pm 1$, so $\alpha_r$ is nonseparating and essential. Since $2g\ge 4$, any word in \eqref{eq:nf-relators} involves at most three generators, misses some $x_r$, and lies in $\Sigma_g\setminus\alpha_r$. Its conjugates represent the same free homotopy class, hence are also nonfilling.
\end{proof}

\subsection{The central subspace, proof of Theorem~\ref{thm:nonfilling}, and a genus-two filling loop}

\begin{definition}\label{def:singular-bivector}
Let $V$ be a finite-dimensional $k$-vector space with dual $V^*$, and for $\xi\in V^*$ define the contraction $\iota_\xi\colon\bigwedge^2 V\to V$ by $\iota_\xi(u\wedge v)=\xi(u)v-\xi(v)u$. A bivector $\beta\in\bigwedge^2 V$ is \emph{singular} if $\iota_\xi(\beta)=0$ for some nonzero $\xi\in V^*$, and \emph{nonsingular} otherwise (equivalently, when $\dim_k V=2g$, the skew-symmetric coefficient matrix of $\beta$ is invertible).
\end{definition}

For a hyperplane $U=\ker(\xi)\subset V$ ($\xi\ne 0$), we have $\beta\in\bigwedge^2 U$ if and only if $\iota_\xi(\beta)=0$; hence $\beta\in\bigwedge^2 V$ is singular if and only if $\beta\in\bigwedge^2 U$ for some hyperplane $U\subset V$.

\begin{lemma}\label{lem:nf-pencil}
In the notation of Construction~\ref{con:class-two-quotient}, there exists a free $R$-submodule $T\subseteq\bigwedge^2_R V_R$ of rank $g$ containing $\Omega$, with $T/R\Omega\cong R^{g-1}$, such that:
\begin{enumerate}[{\rm (1)}]
\item For every hyperplane $U\subset V_R$ obtained by reducing modulo $m$ a primitive integral hyperplane in $H_1(\Sigma_g;\Z)$,
\[
 T\cap\bigwedge\nolimits^2_R U=0.
\]
\item If $m=\ell$ is prime ($R=\F_\ell$), then every nonzero bivector in $T\subset\bigwedge^2_{\F_\ell} V_{\F_\ell}$ is nonsingular.
\end{enumerate}
\end{lemma}

\begin{proof}
For each prime $\ell\mid m$, pick a monic irreducible polynomial $F_\ell(X)\in\F_\ell[X]$ of degree $g$. By the Chinese remainder theorem, there is a monic degree-$g$ polynomial $F(X)\in R[X]$ that reduces to $F_\ell(X)$ modulo every prime $\ell\mid m$. Let $A=R[X]/(F(X))$, which is a free $R$-module with basis $1,X,\dots,X^{g-1}$. For $c\in A$, let $M(c)$ be the $g\times g$ matrix of multiplication by $c$ in this basis, and set
\[
 t\colon A\longrightarrow\bigwedge\nolimits^2_R V_R,\qquad t(c)=\sum_{1\le i,j\le g} M(c)_{ij}\,e_i\wedge f_j,\qquad T=t(A).
\]
The first column of $M(c)$ records the coordinates of $c$ in the basis $1,X,\dots,X^{g-1}$, so $t$ is split injective and $T$ is free of rank $g$. Since $M(1)=I_g$, we have $t(1)=\Omega$, and hence $T/R\Omega\cong R^{g-1}$.

With respect to the ordered basis $(e_1,\dots,e_g,f_1,\dots,f_g)$ of $V_R$, the skew-symmetric matrix of $t(c)$ is
\begin{equation}\label{eq:block-matrix}
 \begin{pmatrix}
 0 & M(c)\\
 -M(c)^{\mathsf{T}} & 0
 \end{pmatrix}.
\end{equation}
For each prime $\ell\mid m$, the quotient $A/\ell A\cong\F_\ell[X]/(F_\ell(X))\cong\F_{\ell^g}$ is a field. Whenever $c\not\equiv 0\pmod{\ell}$, the matrix $M(c)\bmod\ell$ is invertible, and therefore \eqref{eq:block-matrix} is invertible modulo $\ell$. This gives (2) when $m=\ell$, and in general shows that $t(c)\bmod\ell$ is nonsingular whenever $c\not\equiv 0\pmod{\ell}$.

To prove (1), decompose $R$ via the Chinese remainder theorem into prime-power factors $\Z/\ell^a$ ($\ell^a\Vert m$) and work over one such factor. Let $c\in A$ be nonzero over $\Z/\ell^a$. Write $c=\ell^j c_0$ with $0\le j<a$ and $c_0\not\equiv 0\pmod{\ell}$. Let $U_{\Z}\subset H_1(\Sigma_g;\Z)$ be a primitive integral hyperplane lifting $U$, choose a $\Z$-basis $u_1,\dots,u_{2g-1}$ of $U_{\Z}$, and extend it to a $\Z$-basis $u_1,\dots,u_{2g}$ of $H_1(\Sigma_g;\Z)$. If $t(c)\in\bigwedge^2 U$, then the coefficient of $u_r\wedge u_{2g}$ in $t(c)=\ell^j t(c_0)$ vanishes modulo $\ell^a$ for all $1\le r\le 2g-1$; dividing by $\ell^j$ forces those coefficients in $t(c_0)$ to vanish modulo $\ell^{a-j}$, hence modulo $\ell$. Thus $t(c_0)\bmod\ell\in\bigwedge^2(U\bmod\ell)$ is singular, contradicting the nonsingularity of $t(c_0)\bmod\ell$.
\end{proof}

Set $\bar T=T/R\Omega\subseteq W$. For every reduced primitive hyperplane $U\subset V_R$,
\begin{equation}\label{eq:Tbar-disjoint}
 \bar T\cap\im\Bigl(\bigwedge\nolimits^2_R U\longrightarrow W\Bigr)=0:
\end{equation}
indeed, if $t\in T$ and $u\in\bigwedge^2_R U$ represent the same class in $W$, then $t-u=r\Omega$ ($r\in R$), so $u=t-r\Omega\in T\cap\bigwedge^2_R U=0$ by Lemma~\ref{lem:nf-pencil}(1) and $t=r\Omega$.

Given $C\le\bar T$, identify $C$ with $\{0\}\times C\le E$ and set $K=\psi^{-1}(C)\triangleleft\Pi$. The corresponding connected regular unbranched cover $q\colon Z\to\Sigma_g$ has $\pi_1(Z)=K$ and degree $|E|/|C|=N^{2g}m^{\binom{2g}{2}-1}/|C|$.

\begin{lemma}\label{lem:nf-annihilate}
If $w\in K=\psi^{-1}(C)$ represents a nonfilling free homotopy class on $\Sigma_g$, then $\psi(w)=1_E$; hence $K_{\mathrm{nf}}(Z/\Sigma_g)\subseteq\ker\psi$.
\end{lemma}

\begin{proof}
Every nonfilling loop on $\Sigma_g$ is freely homotopic off some \emph{nonseparating} simple closed curve $\alpha$: if it avoids a separating essential curve, both sides have positive genus and we simply pick a nonseparating curve $\alpha$ on the opposite side. Cutting out an open annular neighborhood of $\alpha$ leaves a compact connected subsurface $F\subset\Sigma_g$ of genus $g-1$ with two boundary components. Extending $\alpha$ to a symplectic curve system identifies $H_1(F;\Z)\hookrightarrow H_1(\Sigma_g;\Z)$ with the primitive hyperplane $[\alpha]^\perp=\{v\in H_1(\Sigma_g;\Z) : \omega(v,[\alpha])=0\}$.

Take $w\in K$ representing a loop in $F$. Since $\psi(w)\in\{0\}\times C$ is central in $E$, conjugation in $\Pi$ does not change $\psi(w)$, so we may assume $w\in\pi_1(F)\le\Pi$. Because $\psi(w)\in\{0\}\times C$, the image of $w$ in $V_N=H_1(\Sigma_g;\Z/N)$ is $0$. The inclusion $H_1(F;\Z)\hookrightarrow H_1(\Sigma_g;\Z)$ splits, so $H_1(F;\Z/N)\to H_1(\Sigma_g;\Z/N)$ is injective. Thus $w$ maps to $0$ in $H_1(F;\Z/N)$, which means $w\in[\pi_1(F),\pi_1(F)]\pi_1(F)^N$. By Lemma~\ref{lem:E-properties}(2), $\psi$ kills $\pi_1(F)^N$, and by \eqref{eq:E-comm} it maps $[\pi_1(F),\pi_1(F)]$ into $\{0\}\times\im(\bigwedge^2_R U\to W)$, where $U=\im(H_1(F;R)\to V_R)$ is $[\alpha]^\perp\bmod m$. Since $\im(\bigwedge^2_R U\to W)\cap C=0$ by \eqref{eq:Tbar-disjoint}, we get $\psi(w)=1_E$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:nonfilling}]
Let $m>1$ be the exponent of $C$, so $C\hookrightarrow R^{g-1}=(\Z/m)^{g-1}$ by the invariant factor decomposition. Construction~\ref{con:class-two-quotient} (with modulus $m$) and Lemma~\ref{lem:nf-pencil} identify $C$ with a subgroup of $\bar T\cong R^{g-1}\subseteq W$; put $K=\psi^{-1}(\{0\}\times C)\triangleleft\Pi$. The cover $q\colon Z\to\Sigma_g$ with $\pi_1(Z)=K$ is connected and regular, and its deck group $E/(\{0\}\times C)$ is nilpotent of class at most two.

As noted at the start of Section~\ref{sec:nonfilling}, $K_{\mathrm{nf}}=K_{\mathrm{nf}}(Z/\Sigma_g)$ is normal in $K$. Lemmas~\ref{lem:nf-annihilate} and~\ref{lem:nf-kernel} give $K_{\mathrm{nf}}\subseteq\ker\psi\subseteq K_{\mathrm{nf}}$, whence $K_{\mathrm{nf}}=\ker\psi$ and $K/K_{\mathrm{nf}}\simeq C$. Since $C$ is abelian, $[K,K]\subseteq\ker\psi=K_{\mathrm{nf}}$, and abelianization yields
\[
 H_1(Z;\Z)/L_{\mathrm{nf}}(Z/\Sigma_g)\simeq K/\bigl(K_{\mathrm{nf}}[K,K]\bigr)=K/K_{\mathrm{nf}}\simeq C.\qedhere
\]
\end{proof}

To illustrate concretely what distinguishes filling loops from nonfilling loops on $\Sigma_2$, we exhibit a minimal-crossing filling loop via hyperbolic geometry (compare Girondo, Gonz\'alez-Diez, and Hidalgo \cite[Figure~1]{GGH}) alongside a nonfilling loop admitting no simple representative.

\begin{example}\label{ex:filling-loop-g2}
Identify paired sides of an octagon with cyclic boundary word $a_1,b_1,a_1^{-1},b_1^{-1},a_2,b_2,a_2^{-1},b_2^{-1}$ to obtain $\Sigma_2$ with all eight corners glued to one vertex $V_0$. Connect midpoints of sides inside the octagon by the four chords
\[
 a_1^{-1}\longrightarrow a_2,\qquad
 a_2^{-1}\longrightarrow b_1^{-1},\qquad
 b_1\longrightarrow b_2^{-1},\qquad
 b_2\longrightarrow a_1.
\]
Gluing the sides closes these segments into an immersed loop $\gamma\subset\Sigma_2$ representing $a_1 a_2 b_1^{-1} b_2^{-1}$ (or $a_1 a_2 b_1 b_2$ after replacing $b_1,b_2$ by their inverses). Checking the cyclic order of the eight endpoints shows that the chords intersect transversely in three interior points (pairs $(1,2)$, $(2,4)$, and $(3,4)$). Three double points is minimal for a filling loop on $\Sigma_2$: an immersed loop with $n$ transverse double points forms a $4$-valent graph with $V=n$, $E=2n$, and $F\ge 1$ disk faces, so $-2=\chi(\Sigma_2)=F-n$ forces $n\ge 3$.

The four chords and three crossings divide the octagon into $8$ regions, one around each corner. After side-gluing, these eight sectors fit around $V_0$ into a single open disk bounded by $12$ segments (four corners per crossing). By Beardon \cite[Theorem~7.16.2]{Beardon}, there is a regular convex hyperbolic $12$-gon in $\mathbb{H}^2$ with all interior angles $\pi/2$ (as $\pi/2 < 10\pi/12$). Endowing the complementary $12$-gon with this metric and gluing its six pairs of sides by isometries yields a smooth hyperbolic metric on $\Sigma_2$ (four right angles meet at each crossing) in which $\gamma$ passes straight through every crossing ($\pi/2+\pi/2=\pi$) and is therefore a closed geodesic.

To verify that $\gamma$ is \emph{filling}, suppose instead that $\gamma$ is freely homotopic off an essential simple closed curve $\alpha\subset\Sigma_2$. On this hyperbolic surface, every essential closed curve is freely homotopic to a unique closed geodesic, which is simple when the curve is simple \cite[Propositions~1.3 and~1.6]{FM}. Let $\alpha_0$ be the simple closed geodesic homotopic to $\alpha$. By \cite[Proposition~1.10]{FM}, $\alpha$ and $\alpha_0$ are ambient isotopic on $\Sigma_2$, so applying this isotopy moves a representative of $\gamma$ to a loop $\gamma_1\subset\Sigma_2\setminus\alpha_0$. Cutting $\Sigma_2$ along $\alpha_0$ produces a compact hyperbolic surface $F$ with geodesic boundary. In the universal cover $\mathbb{H}^2$, a connected component $\widetilde F$ of the preimage of $F$ is a closed convex region bounded by disjoint complete geodesics lifting $\alpha_0$, preserved by the hyperbolic deck transformation $g$ corresponding to $\gamma_1$. By convexity, the unique geodesic axis $\operatorname{Axis}(g)\subset\mathbb{H}^2$ lies in $\widetilde F$; moreover, $\operatorname{Axis}(g)$ cannot coincide with a boundary geodesic of $\widetilde F$, because the projection of $\operatorname{Axis}(g)$ to $\Sigma_2$ is the unique closed geodesic $\gamma$ in the free homotopy class of $\gamma_1$ (\cite[Proposition~1.3]{FM}), which has transverse self-intersections whereas $\alpha_0$ is simple. Hence $\gamma\subset\Sigma_2\setminus\alpha_0$, placing $\alpha_0$ inside the open disk $\Sigma_2\setminus\gamma$ and forcing $\alpha_0$ to be nullhomotopic in $\Sigma_2$, a contradiction.

While $\gamma=a_1 a_2 b_1^{-1} b_2^{-1}$ has nonzero primitive homology class on $\Sigma_2$, Theorem~\ref{thm:nonfilling} at $g=2$ and $m=2$ (using $F(X)=X^2+X+1\in\F_2[X]$ in Lemma~\ref{lem:nf-pencil}) also detects homologically trivial filling loops in $[\Pi,\Pi]$, such as $w=[a_1,b_2][a_2,b_1][a_2,b_2]$, whose closed lifts generate the nonzero coset in $H_1(Z;\Z)/L_{\mathrm{nf}}(Z/\Sigma_2)\simeq\Z/2$. Conversely, $a_1^2 b_1^2$ lies in the first handle (missing $a_2$) and is nonfilling, yet has no simple representative because its homology class $2([a_1]+[b_1])$ is nonzero and divisible by $2$.
\end{example}

For regular abelian covers of $\Sigma_g$ ($g\ge 2$), the obstruction disappears.

\begin{proposition}\label{prop:abelian-nonfilling}
If $q\colon Z\to\Sigma_g$ ($g\ge 2$) is a connected finite unbranched regular abelian cover, then $K_{\mathrm{nf}}(Z/\Sigma_g)=\pi_1(Z)$, and so $L_{\mathrm{nf}}(Z/\Sigma_g)=H_1(Z;\Z)$.
\end{proposition}

\begin{proof}
Set $K=\pi_1(Z)=\ker(\Pi\twoheadrightarrow A)$ with finite abelian deck group $A$, and put $B=K_{\mathrm{nf}}(Z/\Sigma_g)\triangleleft\Pi$. Every basic commutator $[x_i,x_j]\in[\Pi,\Pi]\subseteq K$ involves only two of the $2g\ge 4$ standard generators, so it is nonfilling by the dual-arc construction in Lemma~\ref{lem:nf-kernel}. Normality of $B$ in $\Pi$ gives $[\Pi,\Pi]\subseteq B$.

In $H_1(\Sigma_g;\Z)=\Pi/[\Pi,\Pi]$, the subgroup $K$ projects to $\Lambda=\ker(H_1(\Sigma_g;\Z)\to A)$. Write any nonzero $v\in\Lambda$ as $v=tv_0$ with $t>0$ and $v_0$ primitive, and represent $v_0$ by a nonseparating simple closed curve $c\subset\Sigma_g$. Then $c^t$ represents an element of $K$ that is disjoint from a parallel copy of $c$, so it lies in $B$ and projects to $v$. Hence $B$ surjects onto $\Lambda$. Together with $[\Pi,\Pi]\subseteq B\subseteq K$, this gives $B=K$.
\end{proof}

\subsection{The exact quotient and sharp rank bound over a prime field}

Take $m=p$ prime in Construction~\ref{con:class-two-quotient}, with $N=p$ for $p$ odd and $N=4$ for $p=2$. Set $V=H_1(\Sigma_g;\F_p)$ and $W=\bigwedge^2_{\F_p} V/\langle\Omega\rangle$. For an $\F_p$-subspace $C\subseteq W$, define
\[
 C_0=\Span_{\F_p}\bigl\{c\in C : \text{some representative of }c\text{ in }\bigwedge\nolimits^2_{\F_p} V\text{ is singular}\bigr\},
\]
and let $q\colon Z\to\Sigma_g$ be the connected regular cover corresponding to $K=\psi^{-1}(\{0\}\times C)$.

\begin{proposition}\label{prop:pfaffian-nf}
For any $\F_p$-subspace $C\subseteq W$, the cover $q\colon Z\to\Sigma_g$ with $K=\pi_1(Z)$ satisfies
\[
 K/K_{\mathrm{nf}}(Z/\Sigma_g)\simeq H_1(Z;\Z)/L_{\mathrm{nf}}(Z/\Sigma_g)\simeq C/C_0,
\]
and $\dim_{\F_p}(C/C_0)\le g-1$.
\end{proposition}

\begin{proof}
As noted after Definition~\ref{def:singular-bivector}, $\beta\in\bigwedge^2_{\F_p} V$ is singular precisely when $\beta\in\bigwedge^2_{\F_p} U$ for some hyperplane $U=\ker(\xi)\subset V$ ($\xi\in V^*\setminus\{0\}$). Every hyperplane $U\subset V$ arises as the mod-$p$ homology image of a subsurface $F\subset\Sigma_g$ obtained by removing an open annular neighborhood of a nonseparating simple closed curve: rescaling $\xi$ so one coordinate in the dual symplectic basis is $1\in\F_p$ and lifting to an integral covector $\tilde\xi$ with that coordinate $1$ yields a primitive covector, whose intersection dual is realized by a nonseparating simple closed curve $\alpha\subset\Sigma_g$ (equally for $p=2$ and odd $p$), giving $\im(H_1(F;\F_p)\to V)=\ker(\xi)=U$.

For any such cut subsurface $F$ with $U=\im(H_1(F;\F_p)\to V)$, we have
\begin{equation}\label{eq:cut-image}
 \psi(\pi_1(F))\cap(\{0\}\times W)=\{0\}\times\im\Bigl(\bigwedge\nolimits^2_{\F_p} U\longrightarrow W\Bigr).
\end{equation}
The left-to-right inclusion was proved in Lemma~\ref{lem:nf-annihilate}. Conversely, any pure wedge $u\wedge v\in\bigwedge^2_{\F_p} U$ equals $\psi([g,h])$ for elements $g,h\in\pi_1(F)$ lifting $u$ and $v$. Every nonfilling loop is freely homotopic into some cut subsurface $F$, and conjugation acts trivially on $\{0\}\times W$, so \eqref{eq:cut-image} gives $\psi(K_{\mathrm{nf}}(Z/\Sigma_g))=\{0\}\times C_0$. Since $\ker\psi\subseteq K_{\mathrm{nf}}(Z/\Sigma_g)$ by Lemma~\ref{lem:nf-kernel}, it follows that $K/K_{\mathrm{nf}}(Z/\Sigma_g)\simeq C/C_0$. Because $C/C_0$ is abelian, $[K,K]\subseteq K_{\mathrm{nf}}(Z/\Sigma_g)$, and therefore $H_1(Z;\Z)/L_{\mathrm{nf}}(Z/\Sigma_g)\simeq C/C_0$ as well.

Finally, choose a linear complement $C'$ to $C_0$ in $C$, and let $D'\subseteq\bigwedge^2_{\F_p} V$ be its preimage under $\bigwedge^2_{\F_p} V\twoheadrightarrow W$. Every nonzero $\beta\in D'$ is nonsingular (otherwise its image lies in $C'\cap C_0=0$, forcing $\beta\in\F_p\Omega\setminus\{0\}$, which is nonsingular). Identifying $\bigwedge^2_{\F_p} V$ with alternating bilinear forms on $V^*$, a theorem of Gow and Quinlan \cite[Lemma~3]{GQ} bounds by $g$ the dimension of any $\F_p$-subspace of alternating forms on a $2g$-dimensional $\F_p$-vector space whose nonzero elements are all nonsingular (including when $p=2$). Hence $\dim_{\F_p} D'\le g$, and $\dim_{\F_p}(C/C_0)=\dim_{\F_p} C'=\dim_{\F_p} D'-1\le g-1$.
\end{proof}

Lemma~\ref{lem:nf-pencil}(2) shows that the bound $\dim_{\F_p}(C/C_0)\le g-1$ is sharp for all $g\ge 2$ and all primes $p$. Outside this class-two construction, we do not know whether the minimal number of generators of $H_1(Z;\Z)/L_{\mathrm{nf}}(Z/\Sigma_g)$ can exceed $g-1$.

\section{Separating pants homology from nonfilling loops}
\label{sec:pants}

In this section we prove Theorem~\ref{thm:pants} using a two-stage metabelian cover $Z\to Y\to\Sigma_2$ for which $P(Z/\Sigma_2)\subsetneq L_{\mathrm{nf}}(Z/\Sigma_2)$.

\subsection{Essential pairs of pants and the two-stage Heisenberg construction}

To analyze lifts of pairs of pants in the mod-$2$ homology cover of $\Sigma_2$, we first isolate pairs of pants whose boundary circles are all essential.

\begin{definition}\label{def:essential-pants}
An embedded pair of pants $P\subset\Sigma_2$ is \emph{essential} if all three of its boundary circles are essential in $\Sigma_2$ (allowing two boundary circles of $P$ to be isotopic in $\Sigma_2$).
\end{definition}

\begin{construction}\label{con:pants-cover}
Set $R=\Z/17=\F_{17}$.
\begin{enumerate}[{\rm (1)}]
\item Let $p\colon Y\to\Sigma_2$ be the full mod-$2$ homology cover of $\Sigma_2$, corresponding to $\ker(\pi_1(\Sigma_2)\twoheadrightarrow A)$ where $A=H_1(\Sigma_2;\F_2)\cong\F_2^4$. Then $\chi(Y)=16\,\chi(\Sigma_2)=-32$, so $Y$ has genus $17$.
\item Let $r\colon Z\to Y$ be the full mod-$17$ homology cover of $Y$, with $K=\pi_1(Z)=\ker(\pi_1(Y)\twoheadrightarrow V)$ where $V=H_1(Y;R)\cong\F_{17}^{34}$. Since $\pi_1(Y)$ is characteristic in $\pi_1(\Sigma_2)$ and $K$ is characteristic in $\pi_1(Y)$, the subgroup $K$ is normal in $\pi_1(\Sigma_2)$. Thus $q=p\circ r\colon Z\to\Sigma_2$ is a connected regular cover of degree $16\cdot 17^{34}$, and its deck group is metabelian:
\[
 1\longrightarrow V\longrightarrow \pi_1(\Sigma_2)/K\longrightarrow A\longrightarrow 1.
\]
\item Since $17$ is odd, $2$ is invertible in $R$. Endow $H_{17}(Y)=V\times R$ with the Heisenberg product
\begin{equation}\label{eq:heisenberg-mult}
 (u,s)(v,t)=\bigl(u+v,\,s+t+\tfrac{1}{2}\omega(u,v)\bigr)\qquad (u,v\in V,\; s,t\in R),
\end{equation}
where $\omega\colon V\times V\to R$ is the mod-$17$ algebraic intersection pairing on $Y$. Fix standard symplectic generators $a_1,b_1,\dots,a_{17},b_{17}$ of $\pi_1(Y)$ with $\prod_{i=1}^{17}[a_i,b_i]=1$ and mod-$17$ homology classes $e_1,f_1,\dots,e_{17},f_{17}\in V$, and define $\psi\colon\pi_1(Y)\to H_{17}(Y)$ by $a_i\mapsto(e_i,0)$ and $b_i\mapsto(f_i,0)$.
\end{enumerate}
\end{construction}

Bi-additivity of $\frac{1}{2}\omega$ makes \eqref{eq:heisenberg-mult} associative with identity $(0,0)$ and central subgroup $\{0\}\times R$. Since $\omega$ is alternating, $(u,s)^k=(ku,ks)$ for $k\ge 1$, so $H_{17}(Y)$ has exponent $17$ and commutator
\begin{equation}\label{eq:heisenberg-comm}
 [(u,s),(v,t)]=\bigl(0,\,\tfrac{1}{2}\omega(u,v)-\tfrac{1}{2}\omega(v,u)\bigr)=\bigl(0,\,\omega(u,v)\bigr).
\end{equation}
On the surface relator of $Y$, \eqref{eq:heisenberg-comm} gives $\prod_{i=1}^{17}[(e_i,0),(f_i,0)]=(0,17\bmod 17)=(0,0)$, so $\psi\colon\pi_1(Y)\to H_{17}(Y)$ is well defined. Its first coordinate is the mod-$17$ Hurewicz map $\pi_1(Y)\twoheadrightarrow V$ with kernel $K=\pi_1(Z)$, so $\psi(K)\subseteq\{0\}\times R$. Since $[a_1,b_1]\in K$ maps to $(0,1)$ and $R$ is abelian, $\psi|_K$ factors through a surjection
\begin{equation}\label{eq:lambda-def}
 \lambda\colon H_1(Z;\Z)=K^{\mathrm{ab}}\twoheadrightarrow\Z/17.
\end{equation}

\subsection{Elevations of pairs of pants and one-holed tori in $Y$}

We compare the topology in $Y$ of components lying over an essential pair of pants and over an embedded one-holed torus.

\begin{lemma}\label{lem:pants-lift}
In Construction~\ref{con:pants-cover}, let $P\subset\Sigma_2$ be an essential pair of pants, and let $P'$ be a connected component of $p^{-1}(P)\subset Y$. Then $P'$ has genus zero and $Y\setminus\operatorname{int}(P')$ is connected. Consequently, $H_1(P';\Z)\to H_1(Y;\Z)$ is injective with primitive isotropic image.
\end{lemma}

\begin{proof}
Let $c_1,c_2,c_3$ be the boundary circles of $P$, and set $U=\im(H_1(P;\F_2)\to A)$. Since $[c_1]+[c_2]+[c_3]=0$ generates $U$, we have $\dim_{\F_2} U\in\{0,1,2\}$, and $P'\to P$ is regular with deck group $U$. Counting the boundary circles $b'$ of $P'$: if $|U|=1$, each $c_i$ lifts homeomorphically and $b'=3$; if $|U|=2$, two of the $[c_i]$ have order $2$ in $U$ (one preimage each) while the third is trivial (two preimages), so $b'=4$; if $|U|=4$, the $[c_i]$ are the three nonzero elements of $U$, each lifting to $4/2=2$ circles and giving $b'=6$. In all three cases $b'-|U|=2$, and $\chi(P')=-|U|=2-2g(P')-b'$ forces $g(P')=0$.

Let $\mathcal{G}$ be the bipartite dual graph of $p^{-1}(\partial P)$ in $Y$, with one vertex for each component of $p^{-1}(P)$ (a \emph{$P$-vertex}) and one for each component of $p^{-1}(\Sigma_2\setminus\operatorname{int}(P))$ (a \emph{complementary vertex}), joined by an edge for every shared boundary circle. The graph $\mathcal{G}$ is connected and $A$ acts transitively on the $P$-vertices with stabilizer $U$.

Every complementary vertex $C'$ meets at least two distinct $P$-vertices. Indeed, set $C=p(C')$. If $g(C)>0$, then $C$ contains two simple closed curves intersecting once transversely; because $U$ is spanned by the pairwise disjoint boundary curves of $P$, it is isotropic for the mod-$2$ intersection pairing, so the stabilizer $\im(H_1(C;\F_2)\to A)$ of $C'$ contains some $a\notin U$. Any $P$-neighbor $P_1'$ of $C'$ then yields a second neighbor $a(P_1')\ne P_1'$ of $a(C')=C'$. If instead $g(C)=0$, then $C$ cannot be a disk (as $P$ is essential), so it has at least two boundary circles $c_i,c_j$. Joining $x_0\in c_i$ to $x_1\in c_j$ by an embedded arc $\eta_C\subset C$ and closing up via an arc $\eta_P\subset P$ produces a simple closed curve $\beta\subset\Sigma_2$ with $\omega([\beta],[c_i])=1\in\F_2$, so $[\beta]\notin U$. Lifting $\eta_C$ from a lift $\tilde x_0$ on a shared circle of $C'$ and an adjacent $P$-vertex $P_1'$ reaches a lift $\tilde x_1$ on a shared circle of $C'$ and some adjacent $P$-vertex $P_2'$, and continuing by lifting $\eta_P$ inside $P_2'$ terminates at $[\beta](\tilde x_0)\in[\beta](P_1')$, giving $P_2'=[\beta](P_1')\ne P_1'$.

Define a graph $\mathcal{H}$ on the $P$-vertices by connecting two distinct $P$-vertices whenever they share a complementary neighbor in $\mathcal{G}$. Then $\mathcal{H}$ is finite, connected, and vertex-transitive under $A$, with $[A:U]\ge 4$ vertices. Deleting any leaf of a spanning tree keeps $\mathcal{H}$ connected; by vertex-transitivity, $\mathcal{H}\setminus\{P'\}$ is connected. Because each complementary vertex has at least two $P$-neighbors, $\mathcal{G}\setminus\{P'\}$ stays connected, meaning $C_0=Y\setminus\operatorname{int}(P')$ is connected.

Excision and Lefschetz duality give $H_2(Y,P';\Z)\cong H_2(C_0,\partial C_0;\Z)\cong H^0(C_0;\Z)\cong\Z$ and $H_1(Y,P';\Z)\cong H^1(C_0;\Z)$, which is torsion-free. Connectedness of $C_0$ makes $H_2(Y;\Z)\to H_2(Y,P';\Z)$ surjective (sending $[Y]$ to $[C_0,\partial C_0]$), so the exact sequence
\[
 H_2(Y;\Z)\twoheadrightarrow H_2(Y,P';\Z)\xrightarrow{\,0\,} H_1(P';\Z)\longrightarrow H_1(Y;\Z)\longrightarrow H_1(Y,P';\Z)
\]
shows that $H_1(P';\Z)\to H_1(Y;\Z)$ is injective with torsion-free cokernel, i.e.\ primitive image. Since $g(P')=0$, $H_1(P';\Z)$ is spanned by disjoint boundary circles and is therefore isotropic.
\end{proof}

\begin{lemma}\label{lem:one-holed-torus-lift}
In Construction~\ref{con:pants-cover}, let $T\subset\Sigma_2$ be an embedded one-holed torus (with $\partial T$ separating in $\Sigma_2$). Every component $T'$ of $p^{-1}(T)\subset Y$ is a degree-$4$ cover of $T$ of genus $1$ with $4$ boundary circles; consequently, some closed loop in $Z$ projects into $T$ (hence is nonfilling) and has $\lambda$-value $\pm 1\in\Z/17$.
\end{lemma}

\begin{proof}
Pick simple closed curves $\alpha,\beta\subset T$ meeting transversely once. Then $\omega([\alpha],[\beta])=1\in\F_2$, so $U_T=\im(H_1(T;\F_2)\to A)$ has order $4$ and each $T'$ covers $T$ with degree $4$. Because $\partial T$ separates $\Sigma_2$, we have $[\partial T]=0$ in $A$; hence $T'$ has $4$ boundary components, and $\chi(T')=4\chi(T)=-4=2-2g(T')-4$ gives $g(T')=1$.

Choose simple closed curves $\tilde\alpha,\tilde\beta\subset\operatorname{int}(T')$ meeting transversely once ($\omega([\tilde\alpha],[\tilde\beta])=\pm 1$). Using their intersection point as base point, the commutator $w=[\tilde\alpha,\tilde\beta]$ lies in $[\pi_1(Y),\pi_1(Y)]\subseteq K=\pi_1(Z)$, so it lifts to a closed loop in $Z$. Its projection to $\Sigma_2$ lies in $\operatorname{int}(T)\subset\Sigma_2\setminus\partial T$ and is therefore nonfilling, as $\partial T$ is essential in $\Sigma_2$. By \eqref{eq:heisenberg-comm}, $\psi(w)=(0,\pm 1\bmod 17)$, so $\lambda$ sends any closed lift of $w$ to $\pm 1\in\Z/17$.
\end{proof}

\subsection{Proof of Theorem~\ref{thm:pants}}

\begin{proof}[Proof of Theorem~\ref{thm:pants}]
Take $q=p\circ r\colon Z\to Y\to\Sigma_2$ and $\lambda\colon H_1(Z;\Z)\twoheadrightarrow\Z/17$ from Construction~\ref{con:pants-cover} and \eqref{eq:lambda-def}.

Consider first a closed loop $\tilde\gamma$ in $Z$ whose image $q(\tilde\gamma)$ lies in an essential pair of pants $P\subset\Sigma_2$. Its projection $r(\tilde\gamma)$ sits in a single component $P'$ of $p^{-1}(P)$, so up to conjugation in $\pi_1(Y)$ (fixing $\psi(w)\in\{0\}\times R$) it is represented by some $w\in\pi_1(P')\cap K$. Lemma~\ref{lem:pants-lift} says that $\im(H_1(P';\Z)\to H_1(Y;\Z))$ is isotropic, so by \eqref{eq:heisenberg-comm} the subgroup $\psi(\pi_1(P'))$ is abelian of exponent dividing $17$ and $\psi|_{\pi_1(P')}$ factors through $H_1(P';R)$. Primitivity of $H_1(P';\Z)\hookrightarrow H_1(Y;\Z)$ gives injectivity of $H_1(P';R)\to H_1(Y;R)=V$. Since $w\in K$ projects to $0$ in $V$, its class in $H_1(P';R)$ vanishes, giving $\psi(w)=(0,0)$ and $\lambda([\tilde\gamma])=0$.

If instead an embedded pair of pants $P_0\subset\Sigma_2$ has a nullhomotopic boundary circle bounding an embedded disk $D_0\subset\Sigma_2$, either $P_0\subset D_0$ (in which case every loop in $P_0$ is nullhomotopic in $\Sigma_2$ and lifts to a nullhomotopic loop in $Z$, killed by $\lambda$), or $P_0\cup D_0$ is an embedded annulus with core circle $c$. If $c$ is nullhomotopic, every loop in $P_0\cup D_0$ is again nullhomotopic. If $c$ is essential, complete $c$ to a pants decomposition of $\Sigma_2$ and delete pairwise disjoint open annular neighborhoods of the decomposition curves. Any resulting component $P$ adjacent to $c$ is an embedded essential pair of pants with a boundary circle isotopic to $c$ (even if $P$ meets both sides of $c$). Every loop in $P_0\cup D_0$ is freely homotopic to a power of $c$, hence into $P$; lifting the free homotopy to $Z$ leaves homology classes unchanged, so the essential case kills all closed lifts over $P_0$.

Thus $\lambda(P(Z/\Sigma_2))=0$. On the other hand, Lemma~\ref{lem:one-holed-torus-lift} produces, for every embedded one-holed torus $T\subset\Sigma_2$, a closed loop in $q^{-1}(T)$ mapped by $\lambda$ to $\pm 1\in\Z/17$. Its projection to $\Sigma_2$ is nonfilling, so $\lambda$ maps $L_{\mathrm{nf}}(Z/\Sigma_2)$ onto $\Z/17$ and $P(Z/\Sigma_2)\subsetneq L_{\mathrm{nf}}(Z/\Sigma_2)$.
\end{proof}

\section{Separable elements in free groups and punctured spheres}
\label{sec:nf-free}

\subsection{Even-rank free groups and the five-punctured sphere}

Without a surface relator to divide out, the exterior-square construction applies directly to free groups of even rank $r\ge 4$.

\begin{proposition}\label{prop:nf-free}
Let $F$ be a free group of even rank $r\ge 4$, let $p$ be an odd prime, and set $V=H_1(F;\F_p)$. For any nonzero subspace $C\subseteq\bigwedge^2_{\F_p} V$ whose nonzero elements are all nonsingular, there is a normal subgroup $K\triangleleft F$ of index $p^{r+\binom{r}{2}-\dim_{\F_p} C}$ with
\[
 K/K_{\mathrm{sep}}\simeq H_1(K;\Z)/L_{\mathrm{sep}}(K)\simeq (C,+).
\]
\end{proposition}

\begin{proof}
Since $p$ is odd, $2$ is invertible in $\F_p$. Define a group structure on $E=V\times\bigwedge^2_{\F_p} V$ by
\[
 (u,s)(v,t)=\bigl(u+v,\,s+t+\tfrac{1}{2}u\wedge v\bigr).
\]
Then $E$ has order $p^{r+\binom{r}{2}}$, nilpotency class two, exponent $p$, center $\{0\}\times\bigwedge^2_{\F_p} V$, and commutator $[(u,s),(v,t)]=(0,u\wedge v)$. Choose a free basis $x_1,\dots,x_r$ of $F$ with mod-$p$ images $e_1,\dots,e_r\in V$, define $\psi\colon F\twoheadrightarrow E$ by $\psi(x_i)=(e_i,0)$, and put $K=\psi^{-1}(\{0\}\times C)\triangleleft F$. Clearly $[F:K]=p^{r+\binom{r}{2}-\dim_{\F_p} C}$.

Take any $s\in K$ lying in a proper free factor $A\subsetneq F$, and let $U\subsetneq V$ be the isomorphic image of $H_1(A;\F_p)$. As $s$ has trivial image in $V$, it maps to $0$ in $U$ and lies in $[A,A]A^p$. Now $\psi$ kills $A^p$ and sends $[A,A]$ into $\{0\}\times\bigwedge^2_{\F_p} U$; since $\dim_{\F_p} U<r$, every element of $\bigwedge^2_{\F_p} U$ is singular, so it meets $C$ trivially and $\psi(s)=(0,0)$. This gives $K_{\mathrm{sep}}\subseteq\ker\psi$.

Conversely, let $J\triangleleft F$ be normally generated by $x_i^p$ and $[[x_i,x_j],x_k]$ ($1\le i,j,k\le r$). We have $J\subseteq\ker\psi$. In $F/J$, each $[x_i,x_j]$ is central with $[x_i,x_j]^p=[x_i^p,x_j]=1$, so collecting generators gives $|F/J|\le p^{r+\binom{r}{2}}=|E|$ and $\ker\psi=J$. Because $r\ge 4$, every relator of $J$ uses at most three basis elements and hence sits in a proper free factor; taking conjugates yields $\ker\psi=J\subseteq K_{\mathrm{sep}}$. Thus $K_{\mathrm{sep}}=\ker\psi$, so $K/K_{\mathrm{sep}}\simeq (C,+)$, and abelianness of $C$ puts $[K,K]\subseteq K_{\mathrm{sep}}$, giving $H_1(K;\Z)/L_{\mathrm{sep}}(K)\simeq (C,+)$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:separable-even}]
For (1), set $g=r/2\ge 2$. Lemma~\ref{lem:nf-pencil}(2) with $m=p$ provides an $(r/2)$-dimensional subspace $T\subset\bigwedge^2_{\F_p} V$ containing no nonzero singular bivectors (matching \cite[Lemma~3]{GQ}). Applying Proposition~\ref{prop:nf-free} to any $d$-dimensional subspace $C\subseteq T$ yields $K\triangleleft F_r$ of index $p^{r+\binom{r}{2}-d}$ with $K/K_{\mathrm{sep}}\simeq H_1(K;\Z)/L_{\mathrm{sep}}(K)\simeq(\Z/p)^d$.

For (2), identify $F=\pi_1(S_{0,5})$ with $F_4$ on positively oriented meridians $x_1,\dots,x_4$ around four of the five punctures, joined to a base point by disjoint arcs. Taking $r=4$ and $d=2$ in (1) gives $K=\psi^{-1}(\{0\}\times C)\triangleleft F$ of index $p^{4+6-2}=p^8$, and a connected regular cover $q\colon Z\to S_{0,5}$ of degree $p^8$.

Every essential simple closed curve $\alpha\subset S_{0,5}$ separates $S_{0,5}$ into two punctured disks containing two and three punctures, respectively. The fundamental group of either side is a proper free factor of $F$ (its meridians extend to a free basis of $F$ by adjoining all but one meridian on the opposite side). Hence every loop in $K$ disjoint from $\alpha$ is separable in $F$, giving $K_{\mathrm{nf}}(Z/S_{0,5})\subseteq K_{\mathrm{sep}}=\ker\psi$.

Conversely, view $S_{0,5}$ as the complement of five punctures in the sphere $S^2$. Any word using at most three of $x_1,x_2,x_3,x_4$ is supported in $D_0\cap S_{0,5}$ for an embedded closed disk $D_0\subset S^2$ containing two or three of the five punctures: if the word uses only one meridian $x_i$, adjoin a second meridian $x_j$ ($j\ne i$) and take $D_0\subset S^2$ to be a regular neighborhood in $S^2$ of the base point, the selected punctures, and their access arcs. Then $D_0$ encloses two or three punctures and $S^2\setminus D_0$ encloses the remaining three or two (including the fifth), so $\partial D_0\subset S_{0,5}$ is an essential simple closed curve disjoint from the word. Therefore every normal generator $x_i^p$ or $[[x_i,x_j],x_k]$ of $\ker\psi$---and every conjugate thereof---is nonfilling on $S_{0,5}$, giving $\ker\psi\subseteq K_{\mathrm{nf}}(Z/S_{0,5})$. Thus $K_{\mathrm{nf}}(Z/S_{0,5})=\ker\psi$ and both quotients are isomorphic to $(\Z/p)^2$.
\end{proof}

\begin{remark}\label{rem:separability-complex}
By Eastham \cite[Propositions~1.2 and~1.9]{Eastham}, the separability complex of $K\triangleleft F_r$ (respectively, its homological analogue) is connected if and only if $K_{\mathrm{sep}}=K$ (respectively, $L_{\mathrm{sep}}(K)=H_1(K;\Z)$), so both complexes are disconnected for every subgroup $K$ in Theorems~\ref{thm:separable-even}(1) and~\ref{thm:separable-all}(1). Notice also that for every finite regular cover $q\colon Z\to S_{0,5}$, the quotient $H_1(Z;\Z)/L_{\mathrm{nf}}(Z/S_{0,5})$ is finite: by \cite[Theorem~D and Remark~1.5]{BPS}, $H_1(Z;\Q)$ is spanned by closed loops projecting into compact embedded pairs of pants $P\subset S_{0,5}$; the three open disks $D_1,D_2,D_3$ of $S^2\setminus P$ contain $n_1+n_2+n_3=5$ punctures, so either some $n_i\in\{2,3\}$ ($\partial D_i$ is essential and disjoint from $\operatorname{int}(P)$) or some $n_i\ge 4$ ($D_i$ contains an essential curve enclosing two punctures), forcing every loop in $P$ to be nonfilling.
\end{remark}

\subsection{Arbitrary free ranks and punctured spheres via truncated Magnus expansions}

When the rank $r$ of $F_r$ is odd, every bivector in $\bigwedge^2_{\F_p} V$ has even rank at most $r-1$ and is therefore singular, so Proposition~\ref{prop:nf-free} does not apply. Passing to degree three in a truncated Magnus expansion (compare the use of Magnus embeddings for simple closed curves in \cite{Klukowski}) treats every rank $r\ge 2$, every punctured sphere $S_{0,b}$ ($b\ge 4$), and every prime $p$ uniformly, yielding new higher-rank examples for $r\ge 3$ and finite $p$-group covers for prescribed $p$ when $r=2$ (complementing \cite[Theorem~1.7]{FH}).

\begin{proof}[Proof of Theorem~\ref{thm:separable-all}]
For (1), fix a free basis $x_1,\dots,x_r$ of $F_r$ and an $\F_p$-vector space $V$ with basis $X_1,\dots,X_r$. Take the truncated tensor algebra
\[
 B=\bigoplus_{k=0}^3 V^{\otimes k}
\]
over $\F_p$, where products of degree $\ge 4$ vanish. Its augmentation ideal $J=\bigoplus_{k=1}^3 V^{\otimes k}$ has $J^4=0$, so every $1+a\in 1+J$ is invertible with inverse $1-a+a^2-a^3$, and $1+J\subset B^\times$ is a finite $p$-group of order $p^{\dim_{\F_p} J}$. Define the truncated Magnus homomorphism
\[
 \mu\colon F_r\longrightarrow 1+J,\qquad \mu(x_i)=1+X_i\quad (1\le i\le r),
\]
and put $E=\mu(F_r)\le 1+J$. The degree-$1$ part of $\mu(y)-1$ recovers the mod-$p$ Hurewicz map $F_r\twoheadrightarrow H_1(F_r;\F_p)\cong V$.

Writing $[s,t]=st-ts$ for the algebra commutator in $B$, direct expansion gives
\begin{equation}\label{eq:magnus-comm1}
 [1+a,1+b]\equiv 1+[a,b]\pmod{J^3}\qquad (a,b\in J),
\end{equation}
and for $a\in J$, $c\in J^2$ (where $c^2=a^2c=aca=0$ in $B$),
\begin{equation}\label{eq:magnus-comm2}
 [1+a,1+c]=(1+a)(1+c)(1-a+a^2-a^3)(1-c)=1+[a,c].
\end{equation}
Set $X_{r+1}:=X_1$ and define
\[
 z=\sum_{i=1}^r [X_i,[X_i,X_{i+1}]]\in V^{\otimes 3}.
\]
We claim that $z\notin U^{\otimes 3}$ for any proper subspace $U\subsetneq V$. For $\xi\in V^*$, let $\iota_\xi^{(1)}\colon V^{\otimes 3}\to V^{\otimes 2}$ be contraction in the first factor, $\iota_\xi^{(1)}(v_1\otimes v_2\otimes v_3)=\xi(v_1)\,v_2\otimes v_3$. Since $[X_i,[X_i,X_{i+1}]]=X_i\otimes X_i\otimes X_{i+1}-2X_i\otimes X_{i+1}\otimes X_i+X_{i+1}\otimes X_i\otimes X_i$, we have
\[
 \iota_\xi^{(1)}(z)=\sum_{i=1}^r\Bigl(\xi(X_i)\,X_i\otimes X_{i+1}-2\xi(X_i)\,X_{i+1}\otimes X_i+\xi(X_{i+1})\,X_i\otimes X_i\Bigr).
\]
Since $r\ge 2$, we have $X_i\ne X_{i+1}$ for all $i$; the tensor $X_i\otimes X_i$ therefore appears only in the third term of the $i$th summand, with coefficient $\xi(X_{i+1})$. So $\iota_\xi^{(1)}(z)=0$ forces $\xi(X_{i+1})=0$ for every $i$, i.e.\ $\xi=0$. If $z\in U^{\otimes 3}$ for some $U\subsetneq V$, picking a nonzero $\xi\in V^*$ vanishing on $U$ would yield $\iota_\xi^{(1)}(z)=0$, impossible. In particular $z\ne 0$.

By \eqref{eq:magnus-comm1} and \eqref{eq:magnus-comm2}, $\mu([x_i,x_{i+1}])\in 1+[X_i,X_{i+1}]+J^3$, whence $\mu([x_i,[x_i,x_{i+1}]])=1+[X_i,[X_i,X_{i+1}]]$. As $J^3J=JJ^3=0$, multiplying over $1\le i\le r$ sends $\prod_{i=1}^r[x_i,[x_i,x_{i+1}]]$ to $1+z\in E$. Because $J^3$ is central in $1+J$ and $z\ne 0$, the subgroup $C=\{1+cz : c\in\F_p\}\le E$ is central of order $p$, and $C\cap(1+U^{\otimes 3})=\{1\}$ for every proper subspace $U\subsetneq V$. Taking $K=\mu^{-1}(C)\triangleleft F_r$, the quotient $F_r/K\cong E/C$ is a finite $p$-group and $\mu|_K\colon K\twoheadrightarrow C$ is onto.

To verify $\mu(K_{\mathrm{sep}})=\{1\}$, pick $w\in K$ inside a proper free factor $A\subsetneq F_r$ with free basis $y_1,\dots,y_s$ ($s<r$). Form $V_A=\bigoplus_{j=1}^s\F_p Y_j$, the truncated tensor algebra $B_A=\bigoplus_{k=0}^3 V_A^{\otimes k}$ with augmentation ideal $J_A$, and $\mu_A\colon A\to 1+J_A$ sending $y_j\mapsto 1+Y_j$. Since $\mu(y_j)-1\in J$ and $J^4=0$, the map $Y_j\mapsto\mu(y_j)-1$ extends to a unital $\F_p$-algebra homomorphism $\Phi\colon B_A\to B$ satisfying $\mu|_A=\Phi\circ\mu_A$. Write $v_j\in V$ for the degree-$1$ part of $\mu(y_j)-1$ and set $\Phi_1\colon V_A\to V$, $Y_j\mapsto v_j$. Extending $y_1,\dots,y_s$ to a free basis of $F_r$ shows that $v_1,\dots,v_s$ are linearly independent and span a proper subspace $U\subsetneq V$, so $\Phi_1^{\otimes k}\colon V_A^{\otimes k}\hookrightarrow V^{\otimes k}$ maps isomorphically onto $U^{\otimes k}$ ($k=1,2,3$).

Expand $\mu_A(w)=1+\alpha_1+\alpha_2+\alpha_3$ with $\alpha_k\in V_A^{\otimes k}$. Since $\mu(w)=\Phi(\mu_A(w))$ lies in $C\subseteq 1+V^{\otimes 3}$, its degree-$1$ part $\Phi_1(\alpha_1)$ vanishes, giving $\alpha_1=0$; its degree-$2$ part is then $\Phi_1^{\otimes 2}(\alpha_2)=0$, giving $\alpha_2=0$. It follows that $\mu(w)=1+\Phi_1^{\otimes 3}(\alpha_3)\in 1+U^{\otimes 3}$. As $C\cap(1+U^{\otimes 3})=\{1\}$, we must have $\mu(w)=1$. Hence $\mu|_K$ vanishes on $K_{\mathrm{sep}}$ and induces a surjection $H_1(K;\Z)/L_{\mathrm{sep}}(K)\twoheadrightarrow\Z/p$. This proves (1).

For (2), recall that $\pi_1(S_{0,b})\cong F_{b-1}$ has rank $r=b-1\ge 3$. Any essential simple closed curve $\alpha\subset S_{0,b}$ separates $S_{0,b}$ into two punctured disks each containing at least two punctures, whose fundamental groups are proper free factors of $\pi_1(S_{0,b})$ as in the proof of Theorem~\ref{thm:separable-even}(2). Hence $L_{\mathrm{nf}}(Z/S_{0,b})\subseteq L_{\mathrm{sep}}(K)$ for every finite regular cover $Z\to S_{0,b}$ with $K=\pi_1(Z)$, and Part~(1) yields the desired finite $p$-group cover.
\end{proof}

\end{document}